\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Optimal terminal cut sparsifiers by reversible walks}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How well can a graph on $k$ terminals preserve the minimum cost
of separating them in a much larger graph? We prove that the
optimal worst-case factor is of order $\sqrt{\log k/\log\log k}$
as $k$ grows.
In the upper bound we can replace $k$ by the sum of column
maxima of the row-normalized capacity matrix from nonterminals
to terminals, bounded above by its real rank. This dependence
is sharp even for connected simple graphs of maximum degree
three with unit capacities. More generally the algorithm adapts
to alternative routes from these nonterminals to the terminal
set. At constant congestion it suffices to count how many
sources can be identified from a single observed destination
with success probability at least one half. The routes need
not be supplied. We determine the joint worst-case order for
every congestion budget and number of identifiable sources.
We price edges at the terminals separately from internal edges.

For rational capacities a deterministic strongly polynomial
algorithm constructs one graph for all terminal cuts. It also
routes the graph back into the original network with congestion
of the same order. Alternatively we can retain just $O(k)$ edges.
A girth argument shows why these two guarantees must be separated.

The construction assigns lengths to edges. At each distance
scale one matrix inverse supplies a distribution on terminal
pairs for every binary labeling at once. A quadratic rounding
turns disagreement of the pair into a cut of no greater cost.

\end{abstract}

\section{What should replace a junction?}

Three unit edges meet at a junction. Their other endpoints
are terminals. Separating one terminal from the other two
costs one, so a triangle with edge weights $1/2$ preserves
every terminal cut exactly. Its three edges can even be
routed through the junction without overloading any spoke.

With many junctions we have to make all these choices together.
A cheap route for one pair can exhaust an edge that another
pair needs. We set a price on each edge and first ask for
a graph that pays little in total. A walk supplies its terminal
pairs. We then raise the prices of heavily used edges and mix
the resulting graphs.

\subsection{The guarantee}
Let \(G=(V,E,c)\) be a finite undirected graph with nonnegative capacities and \(T\subseteq V\) a set of \(k\ge2\) terminals. Write \(\partial_G A\) for the total capacity across a cut and

\[             m_G(S)=\min_{A\subseteq V,\ A\cap T=S}\partial_G A
                  \qquad(S\subseteq T).\]

A cut sparsifier of quality \(Q\) is a nonnegative weighted graph \(H\) on \textbf{exactly} \(T\) satisfying

\[              m_G(S)\le\partial_H S\le Qm_G(S)
                        \qquad(S\subseteq T).                 \tag{1}\]

We count each undirected edge once. Set

\[   L=\lceil\log_2(2k)\rceil,\qquad
   K=\left\lceil\sqrt{L/\lceil\log_2(2L)\rceil}\right\rceil.\]

\begin{statementblock}{Theorem}{quality}{Optimal quality on the terminal set}

Every such graph admits a cut sparsifier of quality \(O(K)\). It can be chosen with a fractional routing of all its edges in \(G\) of congestion \(O(K)\). For rational capacities both the sparsifier and this routing can be computed in deterministic polynomial bit time. Alternatively one can construct a cut sparsifier of quality \(O(K)\) with \(O(k)\) edges in deterministic polynomial bit time. Both constructions use polynomially many arithmetic operations and comparisons in the vertex and edge counts, independently of capacity bit lengths. For every sufficiently large \(k\), some graphs with at most \(2k\) vertices require quality \(\Omega(K)\) even without a routing or edge restriction.

\end{statementblock}

The same order holds for every partition \(\Pi\) of the terminals into any number of classes. Write \(m_G(\Pi)\) for the least capacity crossing between classes in an extending partition. Indeed,

\[  \tfrac12\sum_{S\in\Pi}m_G(S)\le m_G(\Pi)
             \le \sum_{S\in\Pi}m_G(S).\]

For the first inequality count every crossing edge twice. For the second, take a minimizing cut for each class. Assign each vertex to the first cut side containing it, with any unassigned vertices going to the last class. Only edges in the union of the cut boundaries can cross. The crossing cost in \(H\) is exactly half the sum of its class boundaries. Thus \(2H\) works simultaneously for every partition, at most doubling the quality and congestion. Binary cuts give the same lower bound.

Here a routing sends the capacity of each edge between its endpoints along paths. Congestion bounds the ratio of total load to capacity at each original edge. It implies the upper inequality of (1) by testing a minimizing cut. It also lets any flow in \(H\) run in \(G\) with the same loss. The converse direction for general multicommodity flows is outside the theorem.

To get the sparse version, apply rational spectral sparsification at fixed relative precision to the terminal graph, rounding the comparison upwards. The final girth example shows that in general no linear-size output retains the routing guarantee. Combine parallel edges and delete self-loops and edges of zero capacity. Rank zero or one after grounding needs no sparsification. Components with at most one terminal require no demands. Treat the others independently, with the same global parameter \(K\). For real capacities existence follows also by approximation with positive rationals on the fixed support. There are finitely many simple paths and all routed weights are bounded by the total capacity times the congestion bound. Take a subsequence and use continuity of the finitely many cut minima. In the sparse version first fix the edge support along a subsequence.

\subsection{When \texorpdfstring{$k$}{k} overstates the difficulty}

Suppose there is a positive edge from a nonterminal to a terminal.
Each nonterminal sends its total incident terminal
capacity back to the terminals. It may split the traffic and
use the rest of the network. Assign each destination to at
most one source. A source sending positive traffic counts as
identified if at least half of its traffic reaches destinations
assigned to it. Call the largest number we can identify by
one assignment $b$ for the chosen routing.

For instance suppose two sources each send three quarters to
the same terminal and the rest to different private terminals.
Both would need the shared terminal, so $b=1$. If each sends
exactly half to its private terminal, then $b=2$.

If no edge carries more than twice its capacity, we may
replace $k$ by $b$ in the order of the bound. In particular,
sending everything to one terminal at that congestion gives
constant quality, however many terminals there are.

The algorithm needs no such routing as input.
Theorem~\ref{thm:frontier} gives the sharp tradeoff at every
congestion. Its proof separates the price of reaching the
terminals from the price of moving within the network.

\subsection{Where the improvement comes from}

Makarychev and Makarychev~\cite[Sections 4 and 5]{mm} gave a
polynomial-time bound of order $\log k/\log\log k$ and identified
the optimal quality with a Lipschitz extension constant from
$k$ sites in $\ell_1$ to $\ell_1$. Naor~\cite[discussion after (6)]{naor}
obtained an existence bound of order $\sqrt{\log k}$.
We save a factor of order $\sqrt{\log\log k}$ over that bound.
Each vertex can choose among several radii. If terminal counts
grow too quickly at one radius, they must grow slowly at many
others. The main difficulty is making nearby vertices use nearly
the same radii.

Goranci et al.~\cite[Section 3]{flow} also combine a Laplacian
calculation with price updates. They seek two-way flow guarantees
in subquadratic time. Here the comparison from the original
graph to the smaller one only needs to cover cuts. This allows
a nonlinear rounding after we have fixed the graph, separately
for each binary labeling. The first lemma shows that this step
loses no factor.

Smoothing an indicator and then rounding it nonlinearly also
appears in the metric cotype argument of Cheng, Wang and
Xiang~\cite[Section~2.3]{cwx} and in the geometric-time walk
of~\cite[Sections~3 and~5]{oa}. Here a piecewise quadratic
rounding pays the full weighted cut cost out of one disagreement
probability. The weights can vary from edge to edge.

\subsection{What the lower bound adds}

The lower order also follows from the older discretization
method~\cite[Theorems C.1 and 5.1]{mm} by changing the operator.
On the span of $s$ independent uniform signs send
$\sum a_i\varepsilon_i$ to $a/\sqrt{s}$ in $\ell_1^s$.
The first moment estimate (7) bounds the norm by an absolute
constant. The inverse norm is at most $\sqrt{s}$. Any linear
extension has the form $Uf=\mathbb E[f(\varepsilon)u(\varepsilon)]$
with norm $\max_\varepsilon\|u(\varepsilon)\|_1$. Taking the
trace gives
\[
 \sqrt{s}=\mathbb E\langle\varepsilon,u(\varepsilon)\rangle
 \le\|U\|.
\]
Take $s$ a small constant times $\log k/\log\log k$ in the
discretization theorem. This gives the required lower order
for extension. Our direct graph witness also controls the
number of nonterminals. We use it to
obtain the sharp order even at maximum degree three with
unit capacities.

\section{One inverse pays for all binary labelings}\label{sec:1}

Take a finite set \(Y\), a representative \(a(x)\in T\) for each point, vertex penalties \(\alpha_x\ge0\), undirected edge weights \(u_e\ge0\) and numbers \(0<b_e\le1\). Define

\[ \mu_x=\alpha_x+\sum_{e\ni x}u_e b_e,\qquad
 M=\operatorname{diag}(\mu),\qquad
 R=(M+\mathcal L)^{-1}M ,\]

where \(\mathcal L\) is the Laplacian with conductances \(u_e/b_e\). Omit zero-mass points. They have no cost and may use their own representatives. The matrix \(R\) is stochastic. For an integer \(n\) large enough that \(P=I-M^{-1}\mathcal L/n\) is stochastic, \(R\) averages \(P^j\) with weights \((1+n)^{-1}(n/(1+n))^j\), \(j\ge0\). This follows by summing the geometric series. Thus the number of steps has mean \(n\). The chain is reversible with measure \(\mu\).

\begin{statementblock}{Lemma}{inverse}{A sharp cut bound}

Put weight \(\mu_x R_{xy}\) on the unordered pair of representatives \(a(x),a(y)\) for every ordered pair \(x,y\). Ignore loops. For any terminal indicator \(f\), write \(F=f\circ a\). The weight separated by \(f\) pays for some \(g:Y\to[0,1]\) with cost

\[        \sum_x\alpha_x|g_x-F_x|+\sum_{e=xy}u_e|g_x-g_y|.       \tag{2}\]

\end{statementblock}

\begin{namedproof}{Lemma}{inverse}{Proof}

Indeed let \(h=RF\) and \(I_F=\sum_x\mu_x|F_x-h_x|\). Binarity makes this exactly \(\sum_{x,y}\mu_xR_{xy}|F_x-F_y|\). Stationarity gives \(\sum_x\mu_x(F_x-h_x)=0\). The positive part lives on \(F=1\), so precisely half the disagreement is available as quadratic energy. Using \(\mathcal Lh=M(F-h)\),

\[ \tfrac12 I_F=F^\top M(F-h)
    =\sum_x\mu_x(F_x-h_x)^2+
      \sum_{e=xy}\frac{u_e}{b_e}(h_x-h_y)^2 .\]

A linear rounding would waste this identity near zero and one. Instead put \(\rho(t)=\min(t,1-t)\) and set \(g_x=\phi(h_x)\), where \(\phi(t)=2t^2\) below \(1/2\) and \(\phi(t)=1-2(1-t)^2\) above it. Both formulas agree at the midpoint. For \(i=0,1\) we have \(|\phi(t)-i|\le 2(t-i)^2\). For \(0<b\le1\),

\[ |\phi(t)-\phi(s)|
 \le 2\left((t-s)^2/b+b(\rho(t)^2+\rho(s)^2)\right).\]

On one side of the midpoint this follows by factoring a difference of squares and applying Cauchy-Schwarz. On opposite sides put \(w=\rho(t)+\rho(s)\). Since \(|t-s|=1-w\), it suffices that

\[ (1+b)w^2+2(1-w)^2/b\ge1.\]

The minimum is \(2(1+b)/(2+b+b^2)\ge1\). Multiply the edge estimate by \(u_e\) and sum. The definition of \(\mu\) pays for both the vertex errors and the endpoint terms, proving (2) with budget \(I_F\).

The factor one is sharp. Take two points of opposite labels joined by one edge, with \(\alpha_x=\alpha_y=u_e=b_e=1\). Then \(h=(1/4,3/4)\) and \(I_F=1\). The three absolute differences in (2) sum to at least one.\end{namedproof}

\section{How far the walk moves}\label{sec:2}

The walk needs room to move. A vertex close to the terminals can spend little on this movement. A vertex far from them can spend more, but it must make nearly the same choices as its neighbors. We first find many affordable radii, then fill one unit of mass from the largest radius down.

Let \(d\) be the shortest path metric for positive lengths on a connected graph. Write \(h(x)=d(x,T)\) and choose a nearest terminal \(a(x)\), using \(x\) itself for terminals. Put \(A=2^{\lceil\log_2 K\rceil}\) and \(J=1+\log_2 A\). In particular \(J A^2\gtrsim L\). All balls here are closed and \(\nu\) counts terminals.

Make one list from the \(J\) candidates \(1024 h(x)2^i\), \(0\le i<J\), at every nonterminal. Scan their union in increasing order. Keep the first and then keep a candidate if it is at least twice the last one kept. Every original candidate \(t\) has a kept radius in \((t/2,t]\). These intervals are disjoint for the candidates of one vertex. Thus for each \(x\) off the terminals at least \(J\) kept radii are in \([512h(x),1024 A h(x)]\).

For each kept \(v\) use the set \(Y_v\) of points satisfying

\[  \frac{v}{2048 A}\le h(x)\le\frac v{256},\qquad
  \log_2\frac{\nu B(x,16r)}{\nu B(x,r/64)}
       \le C_0 A^2\, r/v
       \quad(r=2^i v,\ i=0,1,\ldots).                          \tag{3}\]

Take \(C_0\) a sufficiently large fixed integer. Every nonterminal has nonnegative weights \(p_v(x)\) supported where \(x\in Y_v\), summing to one, such that

\[ \sum_v v |p_v(x)-p_v(y)|\lesssim A d(x,y)                     \tag{4}\]

also when terminal weights are set to zero.

Start with \(\lambda_v(x)=\min(1,8192 A d(x,V\setminus Y_v)/v)\). For a nonterminal \(x\) at least half the kept radii in that interval pass (3) with the ball factors widened to \(32\) and \(1/128\). Indeed for each fixed \(i\), the radii \(r=2^i v\) under consideration are separated by factors at least two. The sum of the widened logarithms is at most \(12\log_2 k\): within each residue class of the ordered indices modulo twelve, consecutive ratios telescope by inclusion. All denominators are positive. Weight the sum at \(i\) by \(2^{-i}\) and sum over \(i\). Every failing \(v\) consumes more than \(C_0 A^2\) of at most \(24\log_2 k\). Use \(JA^2\ge L/10\), which follows directly for \(L<256\) and otherwise from \(\log_2\lceil\log_2(2L)\rceil\le (\log_2 L)/2\). A widened pass gives \(\lambda_v(x)=1\) by the triangle inequality, including the height bounds.

Fill one unit of mass in \textbf{decreasing} order of \(v\) using capacities \(4\lambda_v(x)/J\). These suffice by the preceding count. The amount \(p_v(x)\) used is the difference between the cumulative capacities through and before \(v\), each truncated at one. Its change is at most twice the sum of the capacity changes at radii at least \(v\), hence at most \(C A d(x,y)/(Jv)\) by the geometric series. The height restriction allows \(O(J)\) radii per point. This proves (4).

\subsection{Expected distance at one scale}\label{expected-distance-at-one-scale}

Fix \(v\) and apply the common inverse on any subset of \(Y_v\), with any penalties and weights, provided all used edges have

\[           b_{xy}=B d(x,y)/v\le1,\quad B=C_1 A,\quad D=B^2,\]

for a sufficiently large fixed integer \(C_1\). We claim

\[   \sum_{x,y}\mu_x R_{xy} d(a(x),a(y))
                     \lesssim v\sum_x\mu_x .                  \tag{5}\]

Run \(P\) in stationarity. The step length \(d_1\) satisfies \(n\mathbb E[d_1^2\mid Z_0=x]\le v^2/D\) by the definition of \(\mu\). Through any \(j\le n\) steps the total length \(U\) of steps longer than \(v/D\) has expectation at most \(v\).

For a fixed 1-Lipschitz potential take the increments on shorter steps, setting all other increments to zero. Subtract the conditional mean at each start. The resulting sum \(F\) has conditional tail, given its starting point,

\[            \Pr(|F|\ge t)\le 2\exp(D/256-Dt/(16v)).\]

Indeed each centered increment is bounded by \(2v/D\) and total conditional variance by \(v^2/D\). Use \(e^s\le1+s+s^2\) for \(|s|\le1\) at parameters \(\pm D/(16v)\) and iterate. The same holds for the reverse sum \(F'\) given its own starting point. Twice the uncentered short sum equals \(F-F'\) plus the difference of the endpoint conditional means, by antisymmetry. That difference costs at most \(2v/D\).

At \(r=2^i v\) take a maximal \(r/8\)-separated net of the states. Any ball of radius \(3r\) at a state contains at most \(2^{C_0 A^2 r/v}\) net points. Their \(r/64\)-balls are disjoint inside the \(4r\)-ball, and (3) at each net point bounds its mass below by \(2^{-C_0 A^2 r/v}\) times the mass of the \(4r\)-ball. The latter contains a terminal.

If \(r\le d(Z_0,Z_j)<2r\), a net point within \(r/8\) of the start is in both endpoint lists and its distance potential changes by at least \(3r/4\). Unless \(U>r/8\), one centered sum then exceeds \(r/3\) in absolute value. Conditional on its own start, test each direction against its own list. Thus the probability of this distance range with \(U\le r/8\) is at most

\[         4\exp(C_0 A^2 r/v+D/256-Dr/(48v)).\]

Choose \(C_1\) large after \(C_0\). Summing with weights \(2r\) costs \(O(v)\). All other distances cost at most \(v+16U\). Hence the expected displacement is \(O(v)\) up to time \(n\). By stationarity and the triangle inequality it is \(O((1+j/n)v)\) for arbitrary \(j\). Average at the geometric time of mean \(n\) and add the two terminal distances, at most \(v/128\) in total. This proves (5).

\section{A terminal graph at given lengths}\label{sec:3}

Give each edge \(e\) a positive rational length \(\ell_e\). In polynomial time we can construct a nonnegative graph \(H_\ell\) on the terminals with

\[ \partial_{H_\ell} S\ge m_G(S)\quad\text{for all }S,\qquad
 \sum_{a<b} H_\ell(a,b)d(a,b)
           \lesssim K\sum_e c_e\ell_e .                      \tag{6}\]

Here and below choose any ordering of the terminals.

For each original edge \(e=xy\) match the common mass at scale \(v\) only if \(B d(x,y)\le v\). Namely take \(t_{ev}=\min(p_v(x),p_v(y))\) in that case and zero otherwise. Write \(r_e=1-\sum_v t_{ev}\). At each scale use the common inverse with

\[  u_{xy}=c_e t_{ev},\qquad
  \alpha_{xv}=\sum_{e\ni x} c_e(p_v(x)-t_{ev}),\qquad
  b_{xy}=B d(x,y)/v\]

on positive edges. Take the sum of its terminal graphs over all scales. Add weight \(c_e r_e\) between \(a(x)\) and \(a(y)\) for each edge, ignoring loops.

To see domination, fix a terminal indicator \(f\) and put \(F_x=f(a(x))\). At a nonterminal use \(\sum_v p_v(x)g_v(x)\), where \(g_v\) comes from (2). At terminals use \(f\) itself. Across edge \(xy\) compare the matched parts directly. For the remaining mass compare first to \(F_x\) and \(F_y\) at the respective endpoints and pay \(r_e |F_x-F_y|\) between them. A terminal needs no comparison to its representative. Thus the entire weighted variation is covered by the constructed graph across \(f\). Integrating the cut at a uniform threshold in \((0,1)\) gives this variation, so some extending cut has cost no larger.

For the length estimate, each edge satisfies

\[ \sum_v v(p_v(x)+p_v(y)-2t_{ev})\lesssim B d(x,y).\]

Indeed (4) pays for weight differences. The omitted common masses occur only at \(v<B d(x,y)\) and sum to at most one. Also \(r_e h(x)\) is bounded by the same right side since \(h(x)\le v\) at active radii, with zero cost at a terminal. The same holds for \(y\). Thus \(r_e d(a(x),a(y))\lesssim B d(x,y)\). For all the inverse graphs (5) charges at most a constant times

\[       \sum_{v,x} v\alpha_{xv}
            +2\sum_{e,v}v c_e t_{ev} b_{xy}
             \lesssim B\sum_e c_e d(x,y).\]

This proves (6). In particular the error paid for selecting representatives is included in the length budget.

There are at most \(|V|J\) candidate radii. In (3) there is no need to test any \(i\) with \(C_0 A^2 2^i\ge L\). All tests are comparisons of integers after exponentiating in base two. All weights are rational. One uses ordinary linear solves, never a simulation of the geometric waiting time. Shortest paths, selected radii and the fixed number of stages of rational sums and products have polynomial bit length. Clearing denominators and applying determinant bounds gives the same for the inverse and thus for the output. For definiteness \(C_0=10^5\) and \(C_1=10^5\) suffice above.

\section{From total price to edge loads}\label{sec:4}

Here is a deterministic way of removing the prices without testing any terminal cut. Suppose \(m=|E|\ge1\) and capacities are positive after deletion. Maintain nonnegative cumulative scores \(s_e\), initially zero. Put \(D=\lceil\log_2(2m)\rceil\). At each of \(mD\) rounds use

\[       p_e=\frac{2^{\lfloor s_e\rfloor}}
                    {\sum_j 2^{\lfloor s_j\rfloor}},\qquad
       \ell_e=(p_e+1/m)/c_e .\]

Route every edge of \(H_\ell\) on a shortest path. Let \(x_e\) be its total load divided by \(c_e\) and put \(C=\sum_e(p_e+1/m)x_e\). By (6), \(C\lesssim K\). If \(C=0\) this graph and routing suffice. Otherwise give this round coefficient \(\gamma=1/(m C)\) and add \(z_e=\gamma x_e\) to \(s_e\). We have \(0\le z_e\le1\) and \(\sum p_e z_e\le1/m\).

The potential \(\sum_e 2^{s_e}\) grows by a factor at most \(1+2/m\) in a round. Indeed \(2^z\le1+z\) on \([0,1]\) and the exact exponential probabilities are at most twice their rounded versions. Hence every final score is at most \(\log_2 m+2D/\log 2\) while \(\sum\gamma\gtrsim D/K\). Mix the graphs and their paths proportionally to \(\gamma\). Cut domination survives by linearity and the new congestion is \(\max_e s_e/\sum\gamma=O(K)\).

Only the integer parts of the scores enter a new length query. They are at most \(mD\). Thus each query has polynomial bit length independently of previous denominators. The exact scores and the final mixture are sums of polynomially many rationals of polynomial bit length, with one final division for normalization. This proves the bit bound even at unbounded capacity ratios. The integer parts can be found by comparison with the integers through \(mD\). The scale list and linear solves also use polynomially many operations independent of the numerical range. In the optional rational sparsification the upward rounding indices are bounded by a constant times the edge count at fixed precision. This gives strong polynomiality.

\section{A matching graph with one leaf per cell}\label{sec:5}

Here is a direct finite witness for the lower order. Cut a cube into cells by slicing it in many sign directions. Each cell gets a terminal leaf. A cheap family of cuts bounds the length that a proposed sparsifier can buy. A second family tests how much length it must buy.

Take a large dimension \(s\). Use \(m=s^{O(1)}\) sign rows \(\varepsilon_i\in\{-1,1\}^s\) such that

\[       \frac1m\sum_i|\langle\varepsilon_i,z\rangle|
                               \gtrsim |z|_2 .                \tag{7}\]

For example, enumerate a four-wise independent family. Choose \(s\) binary vectors in dimension \(\lceil\log_2(8s^3)\rceil\), each outside the sums of zero through three earlier distinct vectors, which is possible by counting. Pair them modulo two with a uniform binary vector and use the resulting signs. For the scalar sum the second moment is \(|z|_2^2\) and the fourth at most \(3|z|_2^4\). Interpolation proves (7).

Cut \([-1,1]^s\) into full-dimensional cells by rounding down each \(\langle\varepsilon_i,z\rangle+\theta_i\), using distinct rational offsets in \((0,1/4)\) to avoid coincident hyperplanes. Write \(b_C\) for the resulting integer label of cell \(C\). The arrangement uses \(O(ms)\) hyperplanes and has at most \(\sum_{i=0}^s\binom{O(ms)}i=\exp(O(s\log s))\) cells by the usual induction adding one hyperplane and counting the regions on it. Use one vertex and one terminal leaf for each cell. Give the attachment capacity \(\operatorname{vol}(C)/2^s\). For each common facet \(F\) join its two cells with capacity

\[                   \frac{\operatorname{area}(F)}{2^s\sqrt s}.\]

This is rational since the numerator divided by \(\sqrt s\) is the volume of the projection deleting any one coordinate. For each row separately these capacities sum to at most one. Indeed almost every line parallel to that coordinate crosses at most two hyperplanes of that row in the cube. Integrate over its other \(s-1\) coordinates.

Place the cell vertices at \(b_C/m\) in the first norm and place each terminal at its cell\textquotesingle s vector plus its own private unit coordinate. Write \(d_0\) for this cut metric on the vertices. Every internal edge changes one integer by one. Consequently \(\sum_e c_e d_0(e)\le2\). If \(H\) satisfies (1), decomposing \(d_0\) by coordinate thresholds yields

\[                  \sum_{a<b} H(a,b)d_0(a,b)\le2Q,              \tag{8}\]

since each corresponding cut on the original graph is an eligible extension of its terminal cut.

For each cell choose \(z_C\) in its interior and give its terminal the first norm value \(z_C/\sqrt s\). The terminal distances of these values are \(O(d_0)\) by (7) and the unit rounding error per row. Decomposing these new values into threshold cuts and extending each by a minimum cut gives a first norm map on the cell vertices of total weighted variation, including attachments, \(O(Q)\) by (8) and cut domination. More explicitly each real coordinate is its minimum plus a positive sum of indicators with coefficients the successive gaps. Sum their chosen extensions in the same coordinate and use the triangle inequality.

Write \(g(z)\) for the map on the cell containing \(z\), ignoring null boundaries, and \(Z\) for a uniform point of the cube. Two points of one cell have Euclidean distance \(O(1)\) by (7). By the attachment costs,

\[  \mathbb E\|g(Z)-Z/\sqrt s\|_1\lesssim 1+Q,\qquad
  \mathbb E\langle Z,g(Z)\rangle\ge\sqrt s/3-O(1+Q).\]

On each cell integrate by parts in coordinate \(j\) using \(z_j=-\partial_j((1-z_j^2)/2)\). The exterior terms vanish. Every unit normal to an internal face has all coordinates of magnitude \(1/\sqrt s\). Thus the absolute value of the last pairing is at most

\[      \sum_{F=C|C'}\frac{\operatorname{area}(F)}{2^{s+1}\sqrt s}
                              \|g_C-g_{C'}\|_1\lesssim Q .\]

It follows that \(Q\gtrsim\sqrt s\). Take \(s=\lfloor c\log k/\log\log k\rfloor\) for a sufficiently small fixed \(c\) and add isolated terminals up to \(k\). Their singleton cuts have zero price so they cannot help. This proves the asserted lower bound.

\section{Why the two output guarantees are separate}\label{sec:6}

\begin{statementblock}{Proposition}{support}{Routing needs many edges}

For any fixed \(C>0\), insisting on routing the terminal graph with congestion at most \(Q=C K\) while dominating all cuts can require

\[                   k\exp(\Omega_C(\sqrt{\log k\log\log k}))\]

distinct terminal edges. This applies even if all the input vertices are terminals. The issue in this example is reducing edge count while keeping the routing.

\end{statementblock}

\begin{namedproof}{Proposition}{support}{Proof}

Take \(g=\lceil 5Q\rceil\) and \(\Delta=k^{1/(2g)}\). There is a simple graph of girth greater than \(g\) with \(m\gtrsim k\Delta\) unit edges. Indeed, take each pair independently with probability \(\Delta/k\). The expected number of cycles of lengths three through \(g\) is at most \(\sum_{j=3}^g\Delta^j=O(\sqrt k)\), whereas the expected number of edges is \((k-1)\Delta/2\). Delete one edge per surviving short cycle.

Sum the singleton inequalities in (1) to see that the total replacement capacity is at least \(m\). A routing of congestion \(Q\) has total path length, weighted by flow, at most \(Qm\). At least \(m/2\) units therefore travel on paths of length at most \(2Q\). For any one terminal pair at most one such simple path exists by girth. It can carry at most \(Q\). Thus at least \(m/(2Q)\) pairs are needed. Since \(\log\Delta=(\log k)/(2g)\) dominates \(\log Q\), this proves the claim.\end{namedproof}

\section{Rational weights for the sparse output}

Here are the precision details for the final application of
spectral sparsification~\cite{bss}. Ground one vertex in each
component of the terminal graph. The $m$ positive edge Laplacians
$B_i$ now sum to a positive definite matrix $B$ of order $r$.
Ranks zero and one need no reduction. In the proof write
$X_i=B^{-1/2}B_iB^{-1/2}=v_iv_i^\top$, so $\sum_i X_i=I$.

We derive the barrier tests of~\cite[eqs.\ (4a,b) and
Lemmas 19--21]{chs} to track the slack available for rounding.
Take $t=1/32$ and $\delta=1+4t$. Start with $A=0$ between
barriers $\ell=-r/t$ and $u=r/t$. Keep the spectrum strictly
between them and both traces
$\operatorname{tr}(uI-A)^{-1}$ and $\operatorname{tr}(A-\ell I)^{-1}$
at most $t$. Initially both equal $t$.

Move to $u'=u+\delta$ and $\ell'=\ell+1$. The shifted gaps
$U=u'I-A$ and $D=A-\ell'I$ are positive definite since every old
lower gap is at least $1/t$. Write the changes in the traces as
\[
 \Delta_U=\operatorname{tr}((U-\delta I)^{-1}-U^{-1}),\qquad
 \Delta_D=\operatorname{tr}(D^{-1}-(D+I)^{-1}).
\]
Adding $X_i/q$ restores the two bounds whenever $U_i\le q\le L_i$,
where
\[
 U_i=\frac{v_i^\top U^{-2}v_i}{\Delta_U}+v_i^\top U^{-1}v_i,
 \qquad
 L_i=\frac{v_i^\top D^{-2}v_i}{\Delta_D}-v_i^\top D^{-1}v_i .
\]
Indeed $q>v_i^\top U^{-1}v_i$ keeps $U-X_i/q$ positive definite
by conjugation with $U^{-1/2}$. Multiplication gives
\[
 (M\pm X_i/q)^{-1}=M^{-1}\mp
 \frac{M^{-1}X_iM^{-1}}{q\pm v_i^\top M^{-1}v_i}.
\]
Thus the upper trace rises by at most $\Delta_U$ and the lower
trace falls by at least $\Delta_D$ from their shifted values.

Summing the tests replaces each quadratic form by its trace.
For the upper test, $\Delta_U\ge\delta\operatorname{tr}(U^{-2})$
by comparison on each eigenvalue. For the lower test let $z_j$
be the eigenvalues of $D^{-1}$ and put $a_j=z_j/(1+z_j)$.
Then $\sum_j a_j\le t$ and $\Delta_D=\sum_j a_jz_j$.
Weighted Cauchy--Schwarz gives
\[
 \sum_j z_j^2=\Delta_D+\sum_j a_jz_j^2
 \ge \Delta_D+\Delta_D^2 .
\]
Since $\sum_j z_j=\Delta_D+\sum_j a_j$, we obtain
\[
 \sum_i U_i\le 1/(1+4t)+t,\qquad \sum_i L_i\ge 1-t.
\]
Choose the first index with $L_i-U_i\ge t/m$, which exists
by subtraction. Round $U_i$ upwards to a multiple $q$ of
$t/(2m)$. Then $0<U_i\le q\le L_i$, so adding $X_i/q$ to
$A$ preserves both potential bounds. After $N=r/t^2$ steps
divide by $N-r/t$. The spectrum lies in $[1,(1+5t)/(1-t)]$.
Testing on indicators proves cut domination and constant loss,
since grounding preserves differences.

No square roots need be computed. For the unwhitened sum $C$
and shifted upper barrier $u'$, put $W=u'B-C$. The inverse
trace and the two edge tests use
\[
 \operatorname{tr}(W^{-1}B),\qquad
 \operatorname{tr}(W^{-1}B_i),\qquad
 \operatorname{tr}(W^{-1}BW^{-1}B_i).
\]
The old and lower barriers work the same way with the appropriate
sign. All quantities are rational. Since each $U_i$ is nonnegative
and bounded by the upper sum, the grid index is $O(m)$.
Even the product of the denominators of the $N$ increments has
polynomial bit length. Recomputing the solves from $C$ therefore
has polynomial bit cost by determinant bounds. The operation
count is polynomial in the graph size alone.

\section{How many terminals need distinct representatives?}

Let $C=(c_{vt})$ be the capacity matrix from nonterminals $v$
to terminals $t$, with zeros at missing edges. Delete zero rows
and put
\[
 C_v=\sum_t c_{vt},\qquad P_{vt}=c_{vt}/C_v,\qquad
 \tau=\sum_t\max_v P_{vt}.
\]
Set $\tau=0$ for an empty matrix. Write $K(b)$ for the parameter
of the main theorem with $k$ replaced by $\max(2,\lceil b\rceil)$.

The parameter $\tau$ measures how many different terminals
can each attract a large fraction of some row. It can be
small even at full rank. For example, let each of $k$ rows
send a fraction $1/k$ to its own terminal and spread the
remainder uniformly over all $k$ terminals. The resulting
matrix is invertible but $\tau=2-1/k$.
The parameter has an information-theoretic interpretation.
For nonempty $P$, view a row as the law of a terminal given
a nonterminal. Then $\log\tau$ is the maximal leakage of this
channel for any input law of full support~\cite[Theorem~1]{iwk}.
Indeed, let a hidden label $Z$ have joint law $p(z,v)$ with
the row, and draw the terminal from that row. The best guessing
probability after seeing the terminal is
\[
 \sum_t\max_z\sum_v p(z,v)P_{vt}
 \le \tau\max_z\Pr(Z=z).
\]
The last maximum is the best success probability before observation.
To attain the ratio $\tau$, split each row mass into labels private
to that row, each of mass $\epsilon$ except for a possible smaller
remainder. Take $\epsilon$ below the smallest row mass. Each column
then has a maximizing row with a full label of mass $\epsilon$.

\begin{statementblock}{Theorem}{junctions}{A bound from the capacity matrix}
The quality and congestion bounds of the main theorem hold
with $K(\tau)$ in place of $K$, and
$\tau\le\operatorname{rank}_{\mathbb R} C$.
For fixed $k$ and integer $0\le b\le k$, the optimal worst-case
quality is of order $K(b)$ under either restriction
$\tau\le b$ or $\operatorname{rank}_{\mathbb R} C\le b$.
With $h$ nonterminals it is of order $K(\min(k,h))$.
All three lower bounds hold for connected simple graphs
of maximum degree three with unit capacities.
\prooflink{junctions}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{junctions}{Proof}
If $C$ is empty, keep just the edges between terminals. Otherwise
assign each column $t$ to a maximizing row of $P$. Write $F$ for
the zero-one matrix with a one at $(t,v)$ for this assignment.
Then $PF$ is stochastic with trace $\tau$. Its eigenvalues
have modulus at most one and at most $\operatorname{rank} C$
of them are nonzero, counted with multiplicity. This proves
the rank bound.

Fix the positive lengths of (6) and their shortest path metric
$d$. For each positive row take the terminal ball
\[
 B_v=\{t:d(v,t)\le R_v\},\qquad
 R_v=2\sum_{t:c_{vt}>0}P_{vt}\ell_{vt}.
\]
This ball has $P_v$-mass at least $1/2$. In order of increasing
radius keep a ball if disjoint from all previously kept ones.
At most $2\tau$ survive, since each contributes at least $1/2$ to
the sum of column maxima. Choose one representative terminal
per surviving ball. Every $B_v$ meets a surviving ball of
radius at most $R_v$, possibly itself. Its representative
$a(v)$ satisfies $d(v,a(v))\le3R_v$ by going through a common
terminal.

Set direct terminal edges aside. Keep all nonterminal edges.
Replace the terminal edges at $v$ by one edge to $a(v)$ with
capacity $C_v$ and length $d(v,a(v))$. Apply (6) with only
the representatives as terminals, using no demands in a
component with fewer than two. Paths in this graph cost at
least the original shortest path distance. Its total price
is at most six times the original, since
\[
 \sum_v C_v d(v,a(v))\le 6\sum_{v,t}c_{vt}\ell_{vt},
\]
where sums over edges omit zero capacities.

Restore the direct terminal edges and add an edge from $t$
to $a(v)$ of capacity $c_{vt}$ for each original spoke,
omitting loops. These extra edges cost at most seven times
the original spoke price by the triangle inequality. For any
terminal labels take a minimizing extension on the replacement
graph. Use the same nonterminal labels in the original graph.
Each spoke disagreement is bounded by the disagreement on
the replacement edge plus that on the extra edge. Thus the
constructed graph dominates every terminal cut.

This proves (6) with $K(\tau)$ up to an absolute factor.
The representatives may change at each query. The price
updates and routing still use the original graph, so the
congestion argument is unchanged. The additional shortest
paths, averages and comparisons preserve strong polynomiality.
For real capacities use the same approximation on a fixed
support as in the main theorem. Here $\tau$ is continuous
even if the rank changes.

\paragraph{Unit capacities.}
Start with the graph of cells in Section~\ref{sec:5} before
adding isolated terminals. It is connected since a generic
segment between cell interiors crosses only facets. Write $a$
for its number of edges and $m$ again for its number of sign
rows. Replace each edge by $\lceil a c_e\rceil$ unit edges.
There are at most $a(m+2)$ copies in total, since the attachments
have total capacity one and each row contributes at most one.
Every cut costs at least $a$ times as much as before, while
\[
 \sum_e\lceil a c_e\rceil d_0(e)\le 3a
\]
by $d_0(e)\le1$ and the bound preceding (8). Thus a sparsifier
of quality $Q$ for the new graph, divided by $a$, dominates
the old cut minima and satisfies (8) with $3Q$ in place of
$2Q$, by the same threshold cuts. These are the only two
properties used in the integration argument, so $Q\gtrsim\sqrt s$.

\paragraph{Degree three.}
Split each old terminal into a class of leaves, one per incident
unit edge. We need only test cuts constant on each class.
Indeed a sparsifier on the leaves gives a graph on the classes
by summing weights between them.

At each nonterminal of degree $d$ make $d$ vertices called
ports, one per incident edge. Make $d$ row paths and $d$
column paths, all disjoint, each with $d$ vertices. Join port
$i$ to the starts of row $i$ and column $i$. Join vertex $j$
of row $i$ to vertex $i$ of column $j$ for every $i,j$.
Give each port its one external edge. The graph is simple,
connected and has maximum degree three.

In any cut, pair the minority ports injectively with majority
ports, breaking ties arbitrarily. Each pair can be linked
along the minority port's row, the joining edge and the
majority port's column. These paths share no edges. Hence
putting the whole replacement on the majority side removes
at least as many crossing edges as it can add externally.
Conversely every old cut lifts by giving each replacement a
constant label. Thus the minimum for each class cut is
unchanged.

\paragraph{The vertex count.}
The graph still has $\exp(O(s\log s))$ vertices, since the
replacements cost at most quadratic size in the number of
unit edges. For large $b=\min(k,h)$ take
$s=\lfloor c\log b/\log\log b\rfloor$ with $c>0$ small enough
that the whole graph fits on $b$ vertices. Append the missing
terminals in one path from a terminal leaf, all in its class.
This preserves every class minimum. For bounded $b$ a path
of terminals suffices. Subdivide any edge to reach exactly
$h$ nonterminals. A unit path has the same cut minima between
its ends as a unit edge. Taking $h=b$ gives both matrix
lower bounds since $\tau\le\operatorname{rank} C\le h$.
\end{namedproof}

For fixed $0<\varepsilon<1$, choosing $h=\lfloor k^\varepsilon\rfloor$
gives quality at least $\Omega_\varepsilon(K(k))$ on
$k+O(k^\varepsilon)$ vertices. To keep all terminals leaves
on $2k+O(k^\varepsilon)$ vertices, pad instead by replacing
one leaf with a full binary tree of $l+1$ leaves in its class,
where $l$ terminals are missing. Attach the old edge to the root.
This adds $l$ nonterminals. A disagreement costs exactly one
since cutting the old edge suffices and some crossing is necessary.

\section{Let the network choose the destinations}

Suppose that the $k$ positive rows have distinct private
terminals. Even if all rows can cheaply reach a common terminal,
the matrix bound pays for all $k$. We now allow the traffic
to change destinations before measuring how many rows can be
distinguished.

Send $C_v$ units from each positive row $v$ to terminals, allowing
splitting and transit through terminals. Let $Q_v$ be the distribution
of the destination of a unit sampled from that row. Define $b(Q)$
as the largest number of distinct rows for which there are disjoint
sets $D_v$ of terminals satisfying $Q_v(D_v)\ge 1/2$. Thus one
observation identifies any of these rows with probability at least
a half by the same decoding rule. We have
\[
 b(Q)\le 2\sum_t\max_v Q_v(t).
\]
The two-source example from the introduction works with any
number of rows. With $k-1$ private terminals and a shared
terminal receiving three quarters from each row, the left
side is one while the right side is $(k+2)/2$.

\begin{statementblock}{Theorem}{transport}{Choosing the routes without a certificate}
Assume at least one positive row. A single construction gives
quality and congestion at most a constant times
\[
 \inf_{Q,A,H}
   \left(AH+\sqrt{\frac{\log(2b(Q))}{1+\log H}}\right).
\]
Here $H\ge1$, and $Q$ comes from any traffic as above with
congestion at most $A\ge1$. The bound is in particular
$O(A K(b(Q)))$ by taking $H$ comparable to $K(b(Q))$.
It requires neither a routing nor a bound on $b(Q)$ as input.
The sparse alternative and the algorithmic guarantees of the
main theorem still hold. At $A=1$ the worst-case order under
$b(Q)\le b$ for some such routing is $K(b)$ for $1\le b\le k$.
\prooflink{transport}{Proof}
\end{statementblock}

The original spokes give $Q=P$ at congestion one.
For a different example connect a center to $k-1$ other
nonterminals by unit edges. Give each nonterminal one private
terminal edge of capacity one at the leaves and $k-1$ at the
center. Now $\tau=k$, but all traffic can reach the center's
terminal at congestion two. The construction below never has
to identify that particular routing.

\begin{namedproof}{Theorem}{transport}{Proof}
Fix positive lengths and write $W=\sum_e c_e\ell_e$.
For comparison suppose a routing as in the theorem is given
and put $b=b(Q)$. In the shortest path metric $d$ its average
distances $a_v=\sum_{t:Q_v(t)>0} Q_v(t)d(v,t)$ satisfy
$\sum_v C_v a_v\le AW$. Keep disjoint terminal balls of radii
$2a_v$ as in the preceding proof. Their number is at most $b$
by the decoding condition. So there is an assignment $t(v)$
to at most $b$ terminals of cost
\[
 S=\sum_v C_v d(v,t(v))\le 6AW.
\]
This assignment may differ for every choice of lengths.

\paragraph{What does the price test measure?}
There is an exact converse if we permit mixtures. Define
\[
 \alpha_b=\sup_{\ell>0}
   \frac{\min_{R\subseteq T,\ 1\le |R|\le b}
                 \sum_v C_v d_\ell(v,R)}{\sum_e c_e\ell_e}.
\]
Use infinite distance between components. This is exactly the
least congestion of a mixture of deterministic path assignments
using at most $b$ destinations per assignment. Indeed let the
columns of a matrix be all such choices of one simple path per
row, with entries the resulting edge loads divided by capacity.
If none exist both values are infinite. Otherwise a probability
distribution on edges is, up to taking limits, $c_e\ell_e/W$.
The cheapest column against it routes each row along a shortest
path to the chosen set. Its cost is at most the maximum edge load
of any mixture. Conversely, if no mixture has all loads at most
$a$, the compact convex hull of the columns is strictly separated
from the box of vectors bounded above by $a$. A separating normal
pointing toward the hull is nonnegative since the box is unbounded
downwards. Normalize it to sum to one. Every column costs more
than $a$ against this distribution, proving the equality.

The ball argument gives $\alpha_b\le6A$ whenever $b(Q)\le b$.
Conversely a minimizing mixture has
$\sum_t\max_v Q_v(t)\le b$ by convexity. Thus the infimum in
the theorem is comparable to
\[
 \inf_{1\le b\le k,\ H\ge1}
 \left(\max(1,\alpha_b)H+\sqrt{\frac{\log(2b)}{1+\log H}}\right),
\]
using $b(Q)\le 2b$ in the reverse direction.
We will avoid solving the exact median problem in this formula.

\paragraph{Finding a substitute.}
Use a weighted version of the facility radii of Mettu and
Plaxton~\cite{mp}. For a trial $A\le A'\le2A$ set
$\lambda=A'W/b$. Within each component containing a positive
row define $r_x$ for every vertex by
\[
 \sum_u C_u(r_x-d(x,u))_+=\lambda,
\]
summing over positive rows of that component. The left side
is continuous, unbounded and strictly increasing wherever positive.
The triangle inequality gives $r_x\le r_y+d(x,y)$.
Put $s_v=\max(r_v,d(v,T))$. In increasing order of $s_v$
keep $v$ unless a previously kept row is within $4s_v$.
Assign $v$ to a nearest terminal of the row that excluded it,
or of itself if kept. This costs at most
\[
 5\sum_v C_v s_v
 \le 5\sum_v C_v\big(d(v,t(v))+r_{t(v)}\big)
 \le 5(2S+b\lambda)\le 65 A' W .
\]
Indeed for each used terminal $t$ the excesses
$(r_t-d(t,v))_+$ over its assigned rows cost at most $\lambda$.

The closed vertex balls of radii $2s_v$ at kept rows are
disjoint. At most $b$ contain a terminal used by the comparison
assignment. For every other kept row $v$, the rows $u$ within
$r_v$ must travel at least $r_v-d(v,u)$ under that assignment.
Their contribution to $S$ is at least $\lambda$. Thus at most
$b+S/\lambda\le7b$ rows survive.

\paragraph{Removing the guesses.}
Try all integers from one to $k$ for $b$ and all powers of two
from one through $2k$ for $A'$. Congestions above $k$ are
irrelevant up to constants by the original bound $K(k)\le k$.
For each assignment apply the preceding replacement and correction
argument. With the successful guesses the replacement has price
at most $(1+65A')W$ and at most $7b$ representatives. The correction
edges and direct terminal edges together cost at most $(1+65A')W$.
Hence by (6) the output costs $O(A K(b))W$, since
$K(7b)=O(K(b))$. Take the cheapest output measured by shortest
paths in the original graph. Every candidate dominates all cuts.
Section~\ref{sec:4} now applies without knowing which guesses
worked. The radii require only sorting distances and solving one
linear equation on the appropriate interval. All extra operations
have polynomial count and polynomial bit cost under the same
bounds on query lengths. For real capacities the price argument
works directly with real arithmetic. The lower bound follows
by taking $b$ nonterminals in the preceding unit graphs and
routing on the original spokes.

\paragraph{Paying separately for travel and for the walk.}
The product $A K(b)$ overcharges the replacement edges.
We prove the following two-price version of (6). Use any
dyadic $H\ge1$, write $J=1+\log_2 H$ and put
\[
    U=\max\left\{H,\left\lceil\sqrt{\lceil\log_2(2k)\rceil/J}
                                       \right\rceil\right\}.
\]
The price bound in (6) can be replaced, up to an absolute factor,
by
\[
      U\sum_{\text{internal }e}c_e\ell_e+
      H\sum_{\text{other }e}c_e\ell_e,                      \tag{7a}
\]
where internal means that neither endpoint is a terminal.
The cut assertion is unchanged.

Here are all the changes to the proof. In the scale argument
use the stated $J$ candidates at each point. The height
window in (3) uses $H$ in place of its parameter $A$.
Use $U$ in place of $A$ in the growth test, the slopes of
$\lambda_v$ and the walk parameter $B=C_1U$.
The count of failed radii still leaves at least half since
$JU^2\ge\log_2 k$. A widened pass still gives a full unit
of local availability since $U\ge H$. There are $O(J)$
active radii per point, so (4) costs $O(U)$.
The proof of (5) uses the upper bound on the height and
the growth test with $U^2$, hence still applies.

The price calculation in (6) now costs $O(U)$ on internal
edges. On a spoke $xt$ there is no matched mass. Its
contribution to the penalties costs at most a constant times
\[
       c_{xt}\sum_v v p_v(x)
       \le 2048 H c_{xt}h(x)\le 2048 H c_{xt}\ell_{xt}.
\]
Its direct representative edge has length at most $2\ell_{xt}$.
Terminal pairs pay their own price. This proves (7a).

Apply (7a) to the replacement with at most $7b$ terminals.
The internal price is at most $W$. Only the spoke price
can reach $65A'W$. The corrections still cost at most
$(1+65A')W$. Try also all dyadic $1\le H\le 2k$ and take
the cheapest graph at every query as before. The extra
candidates have polynomial count and bit cost. The additional
square root with rounding can be computed by integer comparisons.
Thus the same universal construction achieves
\[
     O\left(AH+\sqrt{\frac{\log(2b)}{1+\log H}}\right)
\]
simultaneously for every admissible traffic and every $H\ge1$.
Rounding $H$ down to a power of two changes only absolute
constants. For $A>k$ or $H>k$ use the original guarantee.

For example, take $H$ of order $(\log(2b))^{1/4}$
when $A\le(\log(2b))^{1/8}$. This still gives $O(K(b))$.
Hence for $1\le b\le k$ the worst quality for graphs admitting
traffic with decoding count at most $b$ and congestion at most
$\max\{1,(\log(2b))^{1/8}\}$ is of order $K(b)$, by the same
unit-capacity examples. More generally any fixed exponent
below $1/2$ works in place of $1/8$ by choosing a sufficiently
small positive power for $H$. The upper constant can then
depend on the exponent. At congestion of order $\sqrt{\log(2b)}$
the choice $H=1$ saves the entire factor $K(b)$ over the
product $A K(b)$ before taking the separate cap $O(K(k))$.
\end{namedproof}

\paragraph{One can also recover the traffic.}
Given $A\ge1$ and $1\le b\le k$, run just the assignment step
with $A'=A$ in the price updates of Section~\ref{sec:4}.
Include every positive row, even in a component with just one
terminal.
If the count exceeds $7b$ or the cost exceeds $65AW$, the
lengths certify that no traffic of congestion $A$ with
$b(Q)\le b$ exists. Otherwise send each row to its assigned
terminal along a shortest path. The same potential proof
mixes these routings with congestion $O(A)$, since $W=2$
in each update. Every round uses at most $7b$ destinations.
By convexity their mixture satisfies
$\sum_t\max_v Q_v(t)\le7b$, even if the destinations change.
Thus the weaker decoding constraint suffices to recover a bound
on the sum of maxima at constant losses in both parameters.
This is a gap test. It need not decide exact feasibility.

\begin{statementblock}{Theorem}{frontier}{Sharp dependence on congestion}
Fix $k\ge2$, an integer $1\le b\le k$ and $A\ge1$.
Put $L=\log(2b)$. Among graphs with $k$ terminals admitting
traffic of congestion at most $A$ with $b(Q)\le b$, the
worst optimal cut quality is comparable to
\[
     R=\min\left\{K(k),\ A+
       \sqrt{\frac{L}{\log(2+\sqrt L/A)}}\right\}.
\]
The same order holds if the replacement must also route
with congestion at most its quality. The constants are absolute.
\prooflink{frontier}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{frontier}{Proof}
Write $x=\sqrt L/A$. In the preceding estimate take
$H=\max(1,\sqrt x)$. For $x\ge1$ the first price
$A\sqrt x=\sqrt{L/x}$ is at most a constant times the
second, and $1+\log H\asymp\log(2+x)$. For $x<1$ both
prices are $O(A)$. The bound $O(K(k))$ always applies.

For the lower bound keep all terminal leaves but route to at
most $b$ of them. A spoke of length $O(A)$ and capacity $O(1/A)$
per unit of traffic costs only $O(1)$ per unit in (8).

For $A<2$ the unit examples suffice since $R\lesssim K(b)$.
For $A\ge2$ and bounded $R$ use a two-edge path between terminals
and pad with isolated terminals. Otherwise take
$s=\lfloor cR^2\rfloor$ for a small absolute $c>0$.
Use the cells, four-wise independent signs and metric of
Section~\ref{sec:5}. Since $R\le K(k)$, the cell count is at most
$\exp(C s\log(2s))\le k$. Pad with isolated terminals.

Divide each interval $[-1,1]$ into
$h=\lceil\sqrt s/A\rceil$ equal parts. Group cells by
the box containing their chosen points $z_C$, breaking ties
arbitrarily. There are at most $b$ groups. Indeed if $x<1$
then $R\lesssim A$ so $h=1$. If $x\ge1$ then
\[
 s\lesssim cL/\log(2+x),\qquad
 \log h\le \log(1+\sqrt s/A)\lesssim\log(2+x).
\]
Thus $s\log h\le L/2\le\log b$ for $b\ge2$ by the choice
of $c$. For $b=1$ we already have $x<1$.

In each nonempty box select the terminal of one member.
Its $d_0$-distance to any cell in that box is $O(A)$.
Indeed two chosen points differ by at most $2A$ in
Euclidean norm. The mean absolute change of the unrounded
sign measurements is at most that norm by the second moment.
Rounding and the private coordinate add at most two.

From each cell of attachment capacity $w$ add a spoke of capacity
$2w/A$ to its selected terminal, merging parallel edges.
Sending the whole row $(1+2/A)w$ along it gives congestion at
most $1+A/2\le A$ and decoding count at most $b$. The added
cost in $d_0$ is $O(\sum w)=O(1)$, preserving (8) up to a constant.
Singleton cuts force isolated terminals to stay isolated.
Every extension still pays for the old edges, so the same
integration by parts gives quality $\gtrsim\sqrt s\asymp R$
even without routing.
\end{namedproof}

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the arguments, compared them with prior work and wrote the paper.
Separate AI readings examined the central proofs. The manuscript
has not undergone external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}